\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\norm}[1]{\lVert#1\rVert}
\title{The sharp finite-time precision cost of witnessing negative spectral weight}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A signed response model can have a small spectrally separated negative component while producing nearly the same finite-time records as a normalized nonnegative spectrum. We determine the sharp logarithmic cost of detecting it with energy-normalized compactly supported drives. For negative mass \(\epsilon\) below a known positive spectral band, the minimax signal satisfies \(\log(1/D)\sim (d/\gamma_d)\log(1/\epsilon)\log(\log(1/\epsilon)/\gamma_d)\), uniformly even when the separation shrinks. Here \(d=2\) for real retarded-response drives and \(d=1\) for a separately calibrated complex one-sided spectral quadratic response; \(\gamma_d\) is the explicit Chebyshev extrapolation distance in the corresponding spectral variable. One designed smooth pulse attains this rate against the entire positive class. The converse uses two fixed normalized spectra with exact moments matched through the maximal permitted order, and holds even for arbitrary adaptive or randomized collections of drives. Every frozen finite menu instead has exact aliases for sufficiently small negative weight. For a fixed gap, sublogarithmic observation duration still forces superpolynomial precision, whereas logarithmic duration suffices for polynomial precision. We give the resulting sharp leading sample exponent under an explicitly stated independent Gaussian readout model and show why allowing a vanishing spectral gap without a prior removes any uniform nonzero tolerance. This quantifies the price of finite-time filtering under a fixed drive norm; a signed response hypothesis is not asserted to be a physical negative-norm quantum state.
\end{abstract}

\section{Question and model}

Positivity of a spectral measure is a basic constraint on a positive-metric Hilbert-space spectral representation. Here we treat a signed candidate \emph{only} as a response model to be rejected, not as an admissible state of a positive Hilbert-space quantum theory. In a previous fixed-band local-response study \cite{prior}, a chosen active pulse could witness a negative spectral residue, and a frozen finite menu could be exactly matched by positive spectra. A residual-dependent filter yielded a linear deterministic error dependence under the earlier filter normalization, but this did not establish the precision cost under a fixed physical drive norm. Low-frequency recovery of spectral sources, moment matching and stable analytic continuation have been studied in other observation contracts \cite{candes,wu,gaillac}. Here the objective is a decision rather than full distribution recovery; the competing positive spectrum may have arbitrary many atoms or a continuum in a fixed band.

Fix \(0<A<B<\infty\), \(T>0\), a low negative band endpoint \(0\le C<A\), and mass \(0<\epsilon<1\). A null is any positive Borel probability measure \(\nu\) on \([0,B]\). An alternative is a real signed measure
\begin{equation}
 \mu=\mu_+-\mu_-,\qquad
 \mu_+([A,B])=1+\epsilon,\quad
 \mu_-([0,C])=\epsilon,                 \label{model}
\end{equation}
where the two positive measures are supported on the indicated disjoint intervals. Hence both hypotheses have the same exact net mass one. The endpoint \(C\) is known, not the location or internal shape of the negative component. We use finite signed measures; point masses are allowed on either side. This freedom of the positive comparator is important for the lower bound.

For the causal response define
\[
 K_\rho(t)=\int_{[0,B]}\frac{\sin(\omega t)}{\omega}\,d\rho(\omega),\qquad
 \dot K_\rho(t)=\int_{[0,B]}\cos(\omega t)\,d\rho(\omega),
\]
with the continuous convention at zero. A real drive \(f\in C_c^\infty(0,T)\) has normalized quadratic response
\begin{align}
 Q_\rho(f)
 &=-2\int_0^T \dot f(t)\int_0^tK_\rho(t-s)f(s)\,ds\,dt\nonumber\\
 &=\int_0^T\int_0^T f(t)f(s)\dot K_\rho(t-s)\,ds\,dt
 =\int|\widehat f(\omega)|^2\,d\rho(\omega),                \label{real}
\end{align}
where \(\widehat f(\omega)=\int_0^T e^{i\omega t} f(t)\,dt\). The integration by parts uses compact support and \(K_\rho(0)=0\). This is a finite-time retarded-response work functional, in fixed calibrated units. In particular it is nonnegative for every null without any sparsity or spectral line-shape assumption.

We compare it with a second, explicitly stronger contract: a separately calibrated one-sided spectral quadratic response \(\int|\widehat f(\omega)|^2d\rho(\omega)\) for \emph{complex} \(f\in C_c^\infty(0,T;\mathbb C)\). For instance this corresponds mathematically to access to both quadratures of a positive-frequency spectral kernel. It is not obtained by simply substituting a complex drive into the real retarded work functional in \eqref{real}. The experimental availability of this stronger readout is an independent assumption. For real drives the kernel of the quadratic form is even; write \(d=2\) and spectral variable \(x=\omega^2\). For the complex contract use \(d=1\) and \(x=\omega\).

The admissible resource is \(\norm{f}_{L^2(0,T)}\le1\). This prevents taking the huge coefficients of an almost perfectly selective filter as free. In both cases define the single-probe uniform margin and all-probe metric separation
\begin{align}
 S_d(\epsilon,C)&=\sup_{\norm f_2\le1}\inf_{\mu,\nu}
        |Q_\mu(f)-Q_\nu(f)|,\nonumber\\
 D_d(\epsilon,C)&=\inf_{\mu,\nu}\sup_{\norm f_2\le1}
        |Q_\mu(f)-Q_\nu(f)|,                \label{gaps}
\end{align}
where the infima range over \eqref{model} and the positive class, and the two suprema use the corresponding real or complex smooth drives. Necessarily \(S_d\le D_d\). Neither definition allows an estimated spectrum to choose its own normalization. The task is to identify the leading precision exponent, including the effect of the spectral gap.

\paragraph{Earlier no-paper closeout and the normalization distinction.}
The public J176 closeout (15 December 2026, no paper or submission) concerned a common first-arrival response on a fixed compact mass band, with a small isolated negative residue compared against a normalized nonnegative K\"all\'en--Lehmann spectrum. Its retained conclusions were a linear deterministic-error scale with mass-dependent compact pulses under the earlier filter normalization, and exact positive-spectrum matching of a fixed finite menu at sufficiently small negative residue. It did not interpret the signed hypothesis as a physical positive-metric state; it was closed without a standalone paper because the main tools were standard local spectral filtering and moment geometry. These are contextual results, not lemmas imported from an unseen report. The finite-menu result is proved below in this paper's own variables.

Here is a self-contained analogue of the linear comparison, distinguishing the resources explicitly. Replace the fixed drive norm by the response-filter cap $\sup_{[0,B]}|\widehat f|\le1$ and allow its time-domain norm to depend on $\epsilon$. For a fixed positive gap, take a continuous real cutoff $\theta$ equal to one on $[0,C]$, zero on $[A,B]$, and between zero and one in between. Choose a real even compact smooth bump $g$ of small support inside $(-T/8,T/8)$ with $\widehat g>0$ on $[0,B]$ as below. The continuous function $\theta/\widehat g$ on the band can be uniformly approximated by a real polynomial in $\omega^d$: this follows by polynomial approximation in the injective variable $x=\omega^d$. For each such fixed polynomial of degree $k$, replacing $\omega^d$ by $X_{d,h}$ of the construction below with sufficiently small $h$, $kh<T/4$, gives arbitrarily small additional error. Multiplying by the bump and a common phase gives the Fourier transform of a finite sum of translates supported in $(0,T)$ (real coefficients for $d=2$, complex allowed for $d=1$). Choose overall approximation error $\tau=\sqrt{\epsilon}/8$ and divide by $1+\tau$ to impose the response-filter cap. Its magnitude is at least $(1-\tau)/(1+\tau)$ on the negative band and at most $\tau/(1+\tau)$ on the positive band. Thus $-Q_\mu(f)\ge c\epsilon$ for all alternatives at sufficiently small $\epsilon$, whereas null responses are nonnegative. For the legal pair $\mu=(1+\epsilon)\delta_A-\epsilon\delta_C$, $\nu=\delta_A$, every cap-normalized query differs by at most $\epsilon$, since the squared response is in $[0,1]$. Hence this different resource convention has a linear minimax separation in the same response model. The construction does not bound $\|f\|_2$; the following sharp factorial law is the price of restoring that bound. This demonstration does not claim to reproduce additional unstated microscopic assumptions of the earlier closeout.

\section{Sharp law}

Put \(L=\log(1/\epsilon)\) and
\begin{equation}
 \gamma_d=\operatorname{arcosh}\!\left(
 \frac{A^d+B^d-2C^d}{B^d-A^d}\right)
 =\operatorname{arcosh}\!\left(1+\frac{2(A^d-C^d)}{B^d-A^d}\right)>0,\qquad
 N_d=\frac{L}{\gamma_d}.
 \label{gamma}
\end{equation}
All logarithms are natural. We keep \(A,B,T\) fixed; \(C\) can depend on \(\epsilon\) arbitrarily with \(C<A\).

\begin{theorem}[Uniform sharp leading logarithm]
For both \(d=1,2\), as \(\epsilon\downarrow0\),
\begin{equation}
 \frac{\log(1/S_d(\epsilon,C))}{d N_d\log N_d}\longrightarrow1,\qquad
 \frac{\log(1/D_d(\epsilon,C))}{d N_d\log N_d}\longrightarrow1.
 \label{law}
\end{equation}
The convergence is uniform over \(C\in[0,A)\), including arbitrarily fast shrinking positive gaps. In fact, with constants depending only on \(A,B,T,d\),
\[
 \log(1/G)=d N_d\log N_d
 \left[1+O\left(\frac1L+\frac1{\log N_d}\right)\right],
 \qquad G=S_d\ \text{or}\ D_d.
\]
The lower separation bound is achieved by a single prescribed smooth drive with a strictly negative response under every alternative. The upper separation bound uses one fixed pair of normalized measures independent of the selected drive, including any randomized or adaptive policy.
\end{theorem}

For fixed \(C<A\), the leading expression is \((d/\gamma_d)L\log L\). Thus the signal is smaller than every fixed power of \(\epsilon\), despite exact identification from a continuum of ideal response data. Even changing from real work probes to the stronger complex spectral contract changes the exponent, not just the constant. If \(\Delta=A-C\downarrow0\),
\begin{equation}
 \gamma_d\sim 2\sqrt{\frac{d A^{d-1}\Delta}{B^d-A^d}}.
 \label{edge}
\end{equation}
The uniform version of \eqref{law} is necessary if the fixed spectral separation is not realistic; it includes the extra \(\log(1/\gamma_d)\) in the precision requirement. It does not include varying observation times or a vanishing positive-band width.

\section{The converse: explicit normalized alias pairs}

For \(x=\omega^d\), write \(a=A^d,\ b=B^d,\ c=C^d\), and let \(u(x)=(2x-a-b)/(b-a)\). The following elementary finite moment construction makes the normalization and support restrictions explicit.

\begin{lemma}
Let \(n\ge1\) and \(x_j\in[a,b]\), \(j=0,\ldots,n\), be the affine images under \(u^{-1}\) of \(\cos(j\pi/n)\). Set
\[
 w_j=\prod_{\ell\ne j}\frac{c-x_\ell}{x_j-x_\ell},
 \qquad \tau_n=\sum_{j=0}^n w_j\delta_{x_j}.
\]
Then \(\int P\,d\tau_n=P(c)\) for every polynomial of degree at most \(n\),
\[
 \tau_n([a,b])=1,\qquad \norm{\tau_n}_{TV}=\cosh(n\gamma_d).
 \label{tv}
\]
\end{lemma}
\begin{proof}
The first identity is Lagrange interpolation, including \(P=1\). The nodes are strictly decreasing and \(c<a\), so \(\operatorname{sign}w_j=(-1)^{n-j}\). Since \(T_n(\cos(j\pi/n))=(-1)^j\), where \(T_n\) is the first-kind Chebyshev polynomial, all terms \(w_j T_n(u(x_j))\) have the same sign. Interpolating \(T_n\circ u\) proves \eqref{tv}, because \(u(c)=-\cosh\gamma_d\). This establishes the exact variation without invoking an unproved approximation argument.
\end{proof}

Take \(n=\lfloor L/\gamma_d\rfloor\), which is at least one for small \(\epsilon\), uniformly in \(C\) because \(\gamma_d\le\gamma_d|_{C=0}\). Put \(\lambda=\epsilon\tau_n\) and lift its atoms back to frequencies \(\omega_j=x_j^{1/d}\). Denote these positive and negative parts by \(\lambda_+,\lambda_-\). By \eqref{tv}, \(\norm{\lambda}_{TV}\le1\), and their masses differ by \(\epsilon\). In particular \(m_-=\lambda_-([A,B])\le1\). Add the same positive measure \(\zeta=(1-m_-)\delta_B\) to both worlds:
\begin{equation}
 \mu=\zeta+\lambda_+-\epsilon\delta_C,\qquad
 \nu=\zeta+\lambda_- .                                  \label{pair}
\end{equation}
Then \(\nu\) is a positive probability measure; \(\mu\) is exactly an alternative with positive mass \(1+\epsilon\) in \([A,B]\) and negative mass \(\epsilon\) at \(C\). The difference has all moments in \(\omega^d\) through degree \(n\) exactly zero. The total variation of the difference is at most \(1+\epsilon\), not an \(n\)-dependent uncontrolled norm.

For \(d=2\), Taylor's series for cosine and the matched even moments imply
\[
 \sup_{|\tau|\le T}
 \left|\int\cos(\omega\tau)\,d(\mu-\nu)\right|
 \le(1+\epsilon)e^{BT}\frac{(BT)^{2n+2}}{(2n+2)!}.
\]
For \(d=1\) the same argument on the exponential gives
\[
 \sup_{|\tau|\le T}
 \left|\int e^{i\omega\tau}\,d(\mu-\nu)\right|
 \le(1+\epsilon)e^{BT}\frac{(BT)^{n+1}}{(n+1)!}.
\]
In the real contract \(Q_\rho\) is the cosine quadratic form; in the complex contract it is the full exponential kernel. For either, \(\norm f_1^2\le T\norm f_2^2\le T\); bounding the kernel difference under its double integral thus gives
\begin{equation}
 D_d\le T(1+\epsilon)e^{BT}\frac{(BT)^{d(n+1)}}{(d(n+1))!}.
 \label{small}
\end{equation}
This is simultaneously valid for every drive, including drives picked in response to previous data. Stirling's estimate yields
\[
 \log(1/D_d)\ge dN_d\log N_d-O(N_d+\log N_d),
\]
uniformly in \(C\). Matching a growing number of moments has produced a genuine positive comparator, not merely a small difference between two arbitrary signed spectra.

\section{Constructive converse to the converse: one actual bounded drive}

Fix a real even, nonnegative, nonzero \(g\in C_c^\infty(-\ell,\ell)\), where \(0<\ell<T/8\) and \(B\ell<\pi/3\). Its Fourier transform is real and satisfies \(0<m\le|\widehat g(\omega)|\le M\) for all \(0\le\omega\le B\), for fixed constants \(m,M\); indeed \(\cos(\omega t)>1/2\) on its support. We construct the selective waveform as finitely many translates of this genuine seed; no distributional time derivatives or infinite-energy pulses are used.

For integer \(k\ge1\) let \(h=T/(4k)\); for sufficiently large \(k\) define the spectral coordinate
\[
 X_{2,h}(\omega)=2(1-\cos(h\omega))/h^2,\qquad
 X_{1,h}(\omega)=\sin(h\omega)/h .
\]
These functions are increasing on \([0,B]\) and approach \(\omega^d\) with their derivatives in that coordinate uniformly. Define \(a_h=X_{d,h}(A), b_h=X_{d,h}(B),c_h=X_{d,h}(C)\), and
\[
 u_h(\omega)=\frac{2X_{d,h}(\omega)-a_h-b_h}{b_h-a_h},\qquad
 \gamma_{d,h}=\operatorname{arcosh}(-u_h(C)).
\]
This distorted variable must be handled uniformly when \(C\) is close to \(A\), rather than replacing \(\gamma_{d,h}\) by \(\gamma_d\) with a nonuniform absolute error. Indeed the derivative of \(X_{2,h}(\sqrt{x})\) is \(\sin(h\sqrt{x})/(h\sqrt{x})\), with its continuous value one at zero; the derivative of \(X_{1,h}(x)\) is \(\cos(hx)\). Both equal \(1+O(h^2)\) over their compact intervals, so differences \(a_h-c_h\) and \(b_h-a_h\) have relative error \(O(h^2)\) even arbitrarily near contact. Taking the ratio in \(1+2(a_h-c_h)/(b_h-a_h)\) shows
\begin{equation}
 \gamma_{d,h}=\gamma_d(1+O(h^2))                      \label{relative}
\end{equation}
uniformly in \(C\), by the elementary behavior of \(\operatorname{arcosh}(1+x)\) on the bounded parameter interval, including its square-root limit at zero.

The Chebyshev ratio
\[
 p_k(\omega)=\frac{T_k(u_h(\omega))}{T_k(u_h(C))}
\]
has \(|p_k|\ge1\) on \([0,C]\) and \(|p_k|\le1/\cosh(k\gamma_{d,h})\) on \([A,B]\). It is a Laurent polynomial in \(e^{ih\omega}\) of degree at most \(k\) in each direction. In the real contract its coefficients \(b_j\) are real and symmetric; in the complex contract they may be complex. The Laurent coefficient norm obeys
\begin{equation}
 \sum_{j=-k}^k |b_j|\le (C_*/h^d)^k,                  \label{l1}
\end{equation}
for a constant \(C_*\) depending on \(A,B,T,d\) only (enlarged if necessary to cover large \(k\)). To verify this, the denominator has magnitude at least one, the Laurent norm of \(u_h\) is at most \(C'/h^d\) because \(b_h-a_h\) stays bounded below, and \(T_{j+1}=2u_h T_j-T_{j-1}\); submultiplicativity and induction give \eqref{l1}. The coefficients can have large cancellation, but the construction and bound do not assume infinitely accurate hardware beyond the prescribed mathematical drive.

Now take the actual smooth drive
\[
 f_0(t)=\sum_{j=-k}^k b_jg(t-T/2-jh),\qquad
 f(t)=f_0(t)/H_k,\quad H_k=\norm g_2(C_*/h^d)^k .
\]
The support is compact in \((0,T)\) because \(kh=T/4\), and \(\norm f_2\le1\). Its Fourier response is exactly
\[
 \widehat f(\omega)=H_k^{-1}e^{i\omega T/2}\widehat g(\omega)p_k(\omega).
\]
For every alternative,
\begin{equation}
 -Q_\mu(f)\ \ge\
 H_k^{-2}\left[m^2\epsilon-\frac{M^2(1+\epsilon)}{\cosh^2(k\gamma_{d,h})}\right].
 \label{cert}
\end{equation}
The null always has \(Q_\nu(f)\ge0\).

Choose \(k=\lceil (L+c_*)/(2\gamma_d)\rceil\), with fixed sufficiently large \(c_*\) depending only on \(m,M\). Uniformly \(k\to\infty\), and \eqref{relative} implies
\[
 2k\gamma_{d,h}\ge L+c_* -O(L/k^2)=L+c_*-o(1).
\]
As \(\cosh^2 v\ge e^{2v}/4\), the bracket in \eqref{cert} is at least \(m^2\epsilon/2\) for all small enough \(\epsilon\), uniformly in \(C\). Thus the one chosen drive gives
\[
 S_d\ge (m^2/2)\epsilon H_k^{-2}>0,\qquad
 \log(1/S_d)\le L+2dk\log k+O(k+1).
\]
Since \(2k=N_d(1+O(1/L))\), and \(L=O(N_d)\) uniformly, this and \eqref{small} prove the theorem including the uniform error order. The design is not claiming that its finite-\(k\) coefficients are unique or individually optimal. It proves the sharp \emph{leading logarithm} of the physically normalized spectral decision margin.

\section{The time resource needed to escape superpolynomial precision}
The factorial cost has a useful joint-time version. Hold \(A,B\) fixed and allow the actual interval \(T=T_\epsilon>0\) and \(C=C_\epsilon<A\) to vary. Continue to use the same unit \(L^2\) budget. Let \(N_d=L/\gamma_d\) as in \eqref{gamma}.
\begin{theorem}[Subcritical time window]
If \(T/N_d\to0\) as \(\epsilon\downarrow0\), then for both \(G=S_d,D_d\),
\[
 \log(1/G)\sim d N_d\log(N_d/T).
\]
For a fixed positive spectral gap \(A-C\), an observation duration of order \(\log(1/\epsilon)\) is necessary and sufficient in order of magnitude to permit some fixed-power precision in \(\epsilon\). This is a time versus precision trade-off, not a claim of linear sensitivity at that time.
\end{theorem}
\begin{proof}
The pair \eqref{pair} is independent of \(T\). With \(n=\lfloor N_d\rfloor\), bound \eqref{small} still applies; since \(\log(N_d/T)\to\infty\) and \(T=o(N_d)\), factorial asymptotics give the required lower bound on \(\log(1/D_d)\). The additional prefactor \(T e^{BT}\) has logarithm negligible relative to \(N_d\log(N_d/T)\), including \(T\to0\).

For the construction, fix once a smooth even seed \(g_0\) supported in \((-1,1)\), of unit \(L^2\) norm and positive integral, and take \(g(t)=\ell^{-1/2}g_0(t/\ell)\), \(\ell=\min(T/8,\pi/(6B))\). Then its Fourier magnitudes on \([0,B]\) are between two fixed positive constants times \(\sqrt\ell\). Choose \(2k\) by rounding upward to the next even integer above
\[
 \frac{L+c_*}{\gamma_d}
 \left(1+C_1(T/N_d)^2\right)
\]
with a fixed sufficiently large \(C_1\), and set \(h=T/(4k)\). The constants in \eqref{relative} are independent of \(T\) when \(h\) is small, as is the constant in \eqref{l1}. Since \(h=O(T/N_d)\), the enlarged degree ensures \(2k\gamma_{d,h}\ge L+c_*\) for all sufficiently small ratios \(T/N_d\). The same seed construction and \eqref{cert} now give \(S_d\ge c\,\ell\epsilon(h^d/C_*)^{2k}\). Here \(2k/N_d\to1\), \(\log(1/h)=\log(N_d/T)+O(1)\), and \(|\log\ell|=O(1+\log^+(1/T))\). These imply the matching upper bound on \(\log(1/S_d)\).

For fixed \(C<A\), \(N_d\) is a constant multiple of \(L\). If \(T=o(L)\) the theorem gives \(\log(1/G)/L\to\infty\), so no prescribed polynomial tolerance suffices. Failure of \(T=\Omega(L)\) would give such a subsequence. Conversely choose a fixed small mesh \(h_0>0\) with both spectral coordinates increasing on the band, and choose \(k=\lceil (L+c_*)/(2\gamma_{d,h_0})\rceil\). A duration \(T\ge 4kh_0\), with a seed of fixed support \(\ell<T/8\), implements exactly this polynomial using the preceding construction. Its coefficient bound is \((C_*/h_0^d)^k\); thus the normalized signal is at least \(\epsilon\exp(-O(L))\), a fixed power of \(\epsilon\). The sufficient duration is \(O(L)\). Constants depend on the fixed gap and the chosen norm, not on the shrinking mass.
\end{proof}
\section{Operational consequences and limits}

\subsection{Noise, repetitions, and an actual precision scale}
For deterministic additive readout error at most \(\delta\) per response, the sign of the separating lower bound in \eqref{cert} gives one-query robust classification whenever a common threshold between the two responses has margin exceeding \(\delta\) on each side. For the two fixed measures \eqref{pair}, every normalized query's two responses differ by at most \eqref{small}; if this is at most \(2\delta\), the common response midpoint is a compatible noisy reading for each hypothesis, including adaptive choices of the pulse. Consequently no number of independently reset queries or private randomization resolves the two worlds under that arbitrary bounded-error contract. The precision threshold has the sharp leading logarithm \eqref{law} from both sides. This is a threshold on the \emph{normalized output}, not a claim that arbitrarily many operations can defeat a systematic amplitude floor.

If instead independent additive Gaussian noise of specified constant variance \(s_0^2>0\) is present on each unit-bounded quadratic readout, with a hard number of trials and fixed worst-case error \(0<\alpha<1/2\), let \(M_\alpha\) be the smallest adequate number of trials. Then
\begin{corollary}
 Uniformly in \(C\) as in the theorem,
 \[
 \log M_\alpha\sim 2dN_d\log N_d .
 \]
\end{corollary}
\begin{proof}
Repeat the fixed separating drive and threshold the sample mean halfway between zero and the guaranteed negative response. Gaussian tails require at most a constant depending on \(s_0,\alpha\) times the inverse squared margin \eqref{cert}. For the fixed pair \eqref{pair}, even an adaptive controller has conditional per-query mean difference bounded by \eqref{small}, hence conditional relative entropy at most its square divided by \(2s_0^2\). The chain rule (including any private random seed with common distribution) bounds total relative entropy by \(M_\alpha\) times this value. Pinsker's inequality and the necessary total variation \(1-2\alpha\) give the matching logarithmic lower bound. No variance-dependent measurement gain or total-energy-across-trials equivalence is assumed.
\end{proof}
The numeric constants below illustrate the fixed-gap leading multipliers \(d/\gamma_d\) when \(A=1/2,B=1\) in fixed frequency units. The observation time is held fixed, and these are asymptotic multipliers, not predicted laboratory counts at moderate \(\epsilon\).
\[
\begin{array}{c|cc}
 C& d=2\ \text{real work}&d=1\ \text{complex contract}\\\hline
 0&1.8205&0.5673\\
 0.25&2.0781&0.7593\\
 0.49&8.7230&3.5473
\end{array}
\]
The coefficients can instead be calculated directly from \eqref{gamma}; calibration of the complex response is an additional resource. Under the real work contract no artificial access to odd moments is used.

\subsection{Finite menus, unknown separation, and drive regularity}
For any preselected finite menu \(f_1,\ldots,f_q\) of compactly supported drives, exact spectral aliasing holds for sufficiently small negative mass in this model, even if noiseless. Indeed all functions \(|\widehat f_j(\omega)|^2\) on the real axis extend to entire functions of \(\omega\) by \(\widehat f_j(z)\overline{\widehat f_j(\bar z)}\). The vector \((1,|\widehat f_1(C)|^2,\ldots,|\widehat f_q(C)|^2)\) lies in the real linear span of the corresponding vectors over \([A,B]\): every real linear functional vanishing on that interval vanishes identically, by analyticity. Write it as a finite signed combination of those vectors and use the first coordinate to obtain total signed mass one. Scaling this representation by \(\epsilon\) and adding shared positive mass, exactly as in \eqref{pair}, gives normalized positive and signed spectra matching every menu entry provided \(\epsilon\) is sufficiently small (depending on the actual menu). This is consistent with the one-pulse theorem, where the waveform is designed using the target mass threshold and the actual gap. It is not a lower bound on the number of pulses when the design can depend on these resources.

Without a positive separation prior no uniform positive tolerance survives even at fixed \(\epsilon\). For example take \(\mu=(1+\epsilon)\delta_A-\epsilon\delta_{A-\eta}\), \(\nu=\delta_A\) with \(0<\eta<A\). Their difference kernel in either contract is at most \(\epsilon T\eta\) uniformly by the derivative bound on cosine or exponential; all normalized responses then differ by at most \(\epsilon T^2\eta\). Thus a vanishing gap can hide a fixed negative mass to arbitrary precision. At exact zero gap the representation of two coincident components is not a negative part of a Jordan decomposition and we do not count it as one. For each fixed disjoint compact-band alternative, ideal knowledge of the complete cosine kernel on an open interval would determine the spectrum uniquely, since it is entire and its even moments determine a finite measure on nonnegative frequencies by polynomial density after squaring the spectral variable. Complex Fourier data give the corresponding ordinary moment uniqueness. None of this implies stable analytic continuation.

The rate is unchanged if a fixed integer Sobolev norm \(\norm f_{H^j(0,T)}\le1\), for any \(j\ge0\), replaces the \(L^2\) norm, using the norm containing the zeroth derivative. The converse still holds because \(\norm f_2\le1\). For the construction use the same translates and divide by \(\norm g_{H^j}(C_*/h^d)^k\); translation and the triangle inequality give the cost bound, altering only a fixed factor in \eqref{cert}. A pure first-derivative norm cap on compactly supported drives is equivalent for this leading result by Poincar\'e's bound and the analogous construction. This does not prove the law with a hard spectral bandwidth, infinite derivative constraints, or finite quantization of waveform coefficients. Those are genuinely different resource assumptions.

The leading Chebyshev distance is the price of extrapolating a tiny separated negative component beyond the permitted positive band; the factorial suppression is the price of hiding that many moments in fixed finite-time records. Both steps are needed. Claims of linear sensitivity based on a filter normalized after spectral selection can miss the latter price. The paper neither attributes a negative spectrum to a physically allowed positive-metric field state nor claims a new super-resolution recovery theorem for sparsely supported measures. It establishes a sharp decision boundary for the stated signed-versus-positive response classes.

\paragraph{Data availability.} This is an analytical study. No empirical datasets are used; the source and diagnostic code accompany the paper.
\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.


\begin{thebibliography}{9}
\bibitem{prior} L. Tao, J176 public closeout, 15 December 2026, \href{https://drive.google.com/file/d/18iBr0Hx0g03D785F1bzd114tUTK6xcvM/view}{local retarded response spectral positivity}.
\bibitem{candes} E. J. Cand\`es and C. Fernandez-Granda, Towards a mathematical theory of super-resolution, \href{https://arxiv.org/abs/1203.5871}{arXiv:1203.5871}.
\bibitem{wu} Y. Wu and P. Yang, Chebyshev polynomials, moment matching, and optimal estimation of the unseen, \href{https://arxiv.org/abs/1504.01227}{arXiv:1504.01227}.
\bibitem{gaillac} C. Gaillac and E. Gautier, Estimates for the SVD of the truncated Fourier transform on \(L^2(\exp(b|\cdot|))\) and stable analytic continuation, \href{https://arxiv.org/abs/1905.11338}{arXiv:1905.11338}.
\end{thebibliography}
\end{document}